\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{caption}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={A quadratic lower bound of 8n\^{}2/7 - O(n) for shortest plans in STRIPS with one precondition and one effect},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{A quadratic lower bound of \(8n^2/7 - O(n)\) for shortest plans
in STRIPS with one precondition and one effect}
\author{Bill Parker\\[2pt]\small Mind37}
\date{December 24, 2026}

\begin{document}
\maketitle
\begin{abstract}
In STRIPS planning with one precondition and one effect per action
(STRIPS\(^1_1\)), plan existence is NP-hard, and it would lie in NP if
every solvable instance had a plan of polynomial length. Let
\(\mathcal L(n)\) be the largest length of a shortest plan over solvable
instances with \(n\) Boolean variables. The strongest earlier quadratic
construction we identified has length \((n^2+11n-50)/2\), and a public
research log conjectures \(\mathcal L(n) \le n^2/2 + Cn\). We show
\(\mathcal L(n) \ge \lfloor (64n^2-136n-31)/56 \rfloor = \tfrac87 n^2 - O(n)\)
for every \(n \ge 10\), refuting that conjecture for every constant
\(C\). A known five-variable controller writes alternating values into a
one-way track. We stretch one controller variable into an ordered chain.
For every track length \(L \ge 1\) and number \(k \ge 1\) of interior
chain variables, the resulting system has a unique farthest reachable
state at distance \(L(L+1)/2 + (14+4k)L + 22 + 7k\). Exactly
\((35+10k)\,2^L\) states are reachable. The distance from the start to
each of them equals the sum of the per-variable minimum flip counts. The
proof reduces arbitrary chain lengths to a single interior variable. We
formalize the three family results and the optimized lower bound in Lean
4. The polynomial-length question remains open.
\end{abstract}

\section{Introduction}\label{introduction}

Imagine thirteen switches, all initially off. The goal is to end with
nine specified switches on and the other four off. If the switches were
independent, nine moves would suffice. Now suppose that each move has a
single condition. For example, one switch may be turned on only while a
second is off. How many moves can such simple rules force? In the
instance in Section \ref{sec:example}, the shortest solution takes
\textbf{161 moves}. Four switches must each change position at least 27
times.

Automated planning asks how to reach a goal by a sequence of allowed
actions. How far must a planner search before it can rule out a
solution? Here an exhaustive search through 160 moves would fail even
though the goal is reachable. We ask how large a step limit must be to
cover every solvable instance of a given size.

In the planning model studied here, STRIPS\(^1_1\), each action tests
one Boolean variable and sets another. Deciding whether a plan exists is
NP-hard {[}1{]}. Whether this problem belongs to NP remains open. A
polynomial bound on shortest-plan length would suffice, since a verifier
could check a short solution by simulating its actions in polynomial
time. This connection motivates the work of Edelkamp and Jonsson {[}2{]}
and Edelkamp, Fink, Gregor, Jonsson and Nebel {[}3{]}.

Let \(\mathcal L(n)\) be the largest length of a shortest plan, over all
solvable STRIPS\(^1_1\) instances with \(n\) Boolean variables, complete
start states and complete goal states. The SAT computations of {[}3{]}
give \(\mathcal L(5) = 29\) and \(\mathcal L(6) = 39\), and an example
of length 50 for \(n = 7\). Earlier work {[}2, 3{]} introduced several
scalable families of instances, including families whose shortest-plan
length grows quadratically {[}3, Table 1{]}.

A public research project on this fragment, lean4-strips11 {[}4{]},
built a five-variable \emph{controller} that feeds alternating values
into a one-way \emph{track}. Its farthest state lies at distance
\((n^2+11n-50)/2\), as we derive independently in Appendix B. The
project's public research log {[}4, HANDOFF.md, \S{}48 addendum 126{]}
reports that no instance was then known to exceed \(n^2/2 + 5.5n\) and
conjectures that

\[\mathcal L(n) \le \frac{n^2}{2} + Cn \quad \text{for some constant } C.\]

Our construction shows why increasing the linear allowance cannot
suffice. We make repeated changes of one controller variable propagate
through a chain of variables. In the optimized construction, both the
number of required changes and the length of the chain grow linearly.
Their product raises the leading quadratic coefficient from \(1/2\) to
\(8/7\). This rules out the proposed bound for every fixed \(C\) while
leaving open the possibility of a quadratic upper bound with a larger
coefficient.

\textbf{Results.} We stretch the controller variable \(h_4\) into an
ordered chain with \(k\) interior copies and determine the resulting
two-parameter family exactly.

\begin{theorem}\label{thm:main}
For integers $L, k \ge 1$, the system $G(L,k)$ of Section \ref{sec:construction}, with track length $L$ and $k$ interior
chain variables, has $n = L + k + 6$ variables and,
from the all-off start:
\begin{enumerate}
\item there is a unique farthest reachable state, and its distance is
  $D(L,k) = \tfrac{L(L+1)}{2} + (14+4k)L + 22 + 7k$;
\item exactly $(35 + 10k)\,2^L$ states are reachable;
\item every reachable state $s$ satisfies $d(s) = \sum_v \mu_v(s)$, where $\mu_v(s)$ is the fewest flips of variable
  $v$ on any plan reaching $s$.
\end{enumerate}
\end{theorem}

Choosing \(L\) and \(k\) well for each \(n\) gives the main bound.

\begin{corollary}\label{cor:floor}
For every $n \ge 10$,
$$\mathcal L(n) \;\ge\; \left\lfloor \frac{64n^2 - 136n - 31}{56} \right\rfloor \;=\; \frac87 n^2 - \frac{17}{7}n - O(1).$$
\end{corollary}

\begin{corollary}\label{cor:refute}
For every constant $C$ there is an $n$ with $\mathcal L(n) > n^2/2 + Cn$. Already
$\mathcal L(13) \ge 161 > 13^2/2 + 5.5\cdot 13 = 156$.
\end{corollary}

The leading coefficient \(8/7\) is \(16/7 \approx 2.29\) times that of
the earlier construction. This compares two constructions; neither is
known to be optimal.

\textbf{Mechanism.} Four ingredients combine:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A fixed controller supplies \emph{demands}, that is, alternating
  writes into the track.
\item
  The track is a shift register: both values travel forward. Writing the
  alternating word of length \(L\) that ends in 1 needs \(L\) demands
  and \(L(L+1)/2\) track steps.
\item
  For \(r \ge 1\), the minimum number of flips of \(h_4\) on a walk
  supplying \(r\) demands and ending at the distinguished controller
  state \(s^*_r\) is \(4r+7\). Each of the \(k\) interior copies must
  also flip at least \(4r+7\) times. The count applies to the whole
  walk.
\item
  The total is about \(L^2/2 + 4kL\). With \(L + k \approx n\), the best
  split is \(L \approx 4n/7\), which gives \(\tfrac87 n^2\).
\end{enumerate}

We reduce the track to demands (Section \ref{sec:track}) and analyze a
seven-variable controller by a finite computation and induction (Section
\ref{sec:controller}). A single representative of the interior chain
suffices even when the copies end in different states. In that case, a
final partial sweep attains the minimum for every copy (Section
\ref{sec:stretch}). Section \ref{sec:example} works through the
thirteen-switch example. Theorem \ref{thm:main} and Corollary
\ref{cor:floor} have been verified in Lean 4 (Section \ref{sec:lean}).

Part 3 of Theorem \ref{thm:main} is stronger than the lower bound needs,
and it is unusual. Minimizing the flips of one variable can force extra
flips of another, so \(d(s)\) can exceed \(\sum_v \mu_v(s)\). Example
\ref{ex:coord} below has a state at distance 4 where that sum is only 2.
In \(G(L,k)\) such conflicts never happen: the shortest-plan distance
splits exactly into independently minimized costs, one per variable, and
every shortest plan to a given state makes the same number of flips of
each variable (Remark \ref{rem:samevector}).

\textbf{Attribution.} The controller, the track, the observation that
\(h_4\) is written \(4L+7\) times on the farthest goal, and a Lean proof
of a forced-write bound for a fixed goal, are all from lean4-strips11
{[}4{]}. Our contributions are:

\begin{itemize}
\tightlist
\item
  the stretching of \(h_4\);
\item
  the exact analysis of the two-parameter family;
\item
  the optimization and a Lean formalization of the family results and
  lower bound;
\item
  the independent derivation of the earlier formula in Appendix B.
\end{itemize}

\section{Preliminaries}\label{preliminaries}

\textbf{Model.} There are \(n\) Boolean variables. A \emph{literal} is
\(+v\) (``\(v\) is on'') or \(-v\) (``\(v\) is off''). An action
\(p \to e\) consists of two literals on different variables. In a state
where \(p\) holds and \(e\) does not, it makes \(e\) hold and changes
nothing else. So every step flips exactly one variable. A \emph{plan}
from \(s\) to \(t\) is a sequence of applicable actions leading from
\(s\) to \(t\). We write \(d(t)\) for the length of a shortest plan from
the start state to \(t\), or \(\infty\) if there is none.

\textbf{Relation to other conventions.} Bylander's STRIPS\(^1_1\)
{[}1{]} and the formulation of {[}3{]} allow up to one precondition and
one effect per action. We use instances of a more restricted form:

\begin{itemize}
\tightlist
\item
  exactly one precondition;
\item
  precondition and effect on different variables;
\item
  complete start and goal states;
\item
  unit action costs.
\end{itemize}

An action whose effect already holds changes nothing, and removing such
steps never lengthens a plan. Our instances are therefore instances of
the general fragment, and a lower bound in our model is a lower bound
there. With partial goals allowed, a complete goal is a special case.

Complementing a variable everywhere (in both states and in every action)
preserves shortest-plan lengths. So we may assume that the start is the
all-off state \(\mathbf 0\).

\textbf{Forced flips.} For a variable \(v\) and a reachable state \(t\),
let \(\mu_v(t)\) be the fewest flips of \(v\) on any plan from
\(\mathbf 0\) to \(t\), and let \(S(t) = \sum_v \mu_v(t)\). Every plan
to \(t\) flips each \(v\) at least \(\mu_v(t)\) times, and flips one
variable per step, so \[d(t) \;\ge\; S(t). \tag{1}\] Bounds of this kind
are standard in planning, as additive cost partitioning {[}5{]}.
Equality is not the rule.

\begin{example}\label{ex:coord}
Take four variables $a, b, c, d$ and the actions
$-a\to+c$, $+b\to-c$, $-a\to+d$, $+b\to-d$, $+c\to+a$, $+d\to+a$, $+c\to+b$, $+d\to+b$.
The goal $a = b = 1$, $c = d = 0$ is at distance 4 (for example: $c$ on, $a$ on, $b$ on, $c$ off). Yet
$\mu_a = \mu_b = 1$ and $\mu_c = \mu_d = 0$, since either helper can be avoided, so $S = 2$. Some temporary work is
unavoidable even though no particular variable is forced to do it.
\end{example}

\section{The construction}\label{sec:construction}

\textbf{Variables.} The controller has five variables \(h_0,\dots,h_4\).
The construction adds an ordered chain \(h_4, x_1, \dots, x_k, z\),
which starts at the controller variable \(h_4\), and a track
\(c_1, \dots, c_L\). So \(G(L,k)\) has \(n = 5 + k + 1 + L = L + k + 6\)
variables and the \(2L + 2k + 14\) actions of Table \ref{tab:actions}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Group & Actions \\
\midrule
controller, internal (8) & $+h_2\to-h_0,\ +h_1\to+h_4,\ -h_2\to+h_4,\ -h_4\to-h_1,$ \\
 & $-h_4\to+h_2,\ +h_2\to+h_3,\ -h_1\to+h_0,\ -h_1\to-h_3$ \\
end of chain (4) & $+z\to+h_1,\ +z\to-h_2$ (effects), $\ +h_3\to-z,\ -h_0\to-z$ (resets of $z$) \\
chain ($2k+2$) & $+u\to+v$ and $-v\to-u$ for consecutive $u,v$ in $(h_4,x_1,\dots,x_k,z)$ \\
writes (2) & $+h_0\to+c_1$ (``plus''), $\ -h_3\to-c_1$ (``minus'') \\
track ($2L-2$) & $+c_i\to+c_{i+1}$ and $-c_i\to-c_{i+1}$ for $1\le i<L$ \\
\bottomrule
\end{tabular}
\caption{The actions of $G(L,k)$. The start is all off.}\label{tab:actions}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=10mm and 12mm, every node/.style={font=\small},
  box/.style={draw, rounded corners, minimum height=8mm, inner sep=4pt}, ->, >=Stealth]
\node[box] (hub) {controller $h_0,\dots,h_3$};
\node[box, right=16mm of hub] (h4) {$h_4$};
\node[box, right=of h4] (x1) {$x_1$};
\node[right=5mm of x1] (dots) {$\cdots$};
\node[box, right=5mm of dots] (xk) {$x_k$};
\node[box, right=of xk] (z) {$z$};
\node[box, below=18mm of hub] (c1) {$c_1$};
\node[box, right=of c1] (c2) {$c_2$};
\node[right=5mm of c2] (cd) {$\cdots$};
\node[box, right=5mm of cd] (cL) {$c_L$};
\draw ([yshift=1.5mm]hub.east) -- node[above]{\scriptsize sets $+h_4$} ([yshift=1.5mm]h4.west);
\draw ([yshift=-1.5mm]h4.west) -- node[below]{\scriptsize read by} ([yshift=-1.5mm]hub.east);
\draw (h4) -- node[above]{\scriptsize on} (x1);
\draw (xk) -- node[above]{\scriptsize on} (z);
\draw[bend left=25] (z) to node[below]{\scriptsize off} (xk);
\draw[bend left=25] (x1) to node[below]{\scriptsize off} (h4);
\draw (z.north) to[out=105,in=75] node[above]{\scriptsize $z$ sets $+h_1$, $-h_2$} ([xshift=-6mm]hub.north);
\draw[dashed] ([xshift=6mm]hub.north) to[out=50,in=135] node[pos=0.5, fill=white, inner sep=1pt]{\scriptsize resets $z$ ($+h_3$ or $-h_0$)} (z.north west);
\draw (hub) -- node[left, align=right]{\scriptsize $+c_1$ if $h_0$\\[-1pt]\scriptsize $-c_1$ if $\neg h_3$} (c1);
\draw (c1) -- node[above]{\scriptsize copy} (c2);
\draw (cd) -- (cL);
\end{tikzpicture}
\caption{Schematic of $G(L,k)$. The controller turns $h_4$ on (through $+h_1$ or $-h_2$) and reads $h_4$ in two of its
actions. The chain turns on from left to right and off from right to left; the only way to turn $h_4$ off is through
$x_1$. The far end $z$ carries the two effects that $h_4$ has in the original controller, and the controller resets $z$
(dashed) when $h_3$ is on or $h_0$ is off. The controller writes $+c_1$ when $h_0$ is on and $-c_1$ when $h_3$ is off;
the track copies both values forward and never influences the controller.}\label{fig:construction}
\end{figure}

\textbf{Relation to the original engine.} The original controller of
{[}4, engine.py{]} has \(+h_4\to-h_2\), \(+h_4\to+h_1\), \(+h_3\to-h_4\)
and \(-h_0\to-h_4\) in place of the four end-of-chain actions. It has no
chain, so it has \(n = L + 5\) variables. In \(G(L,k)\), the two effects
of \(+h_4\) move to the far end \(z\) of the chain, and so do the two
actions that turned \(h_4\) off.

\textbf{Structure.} Three facts are used throughout:

\begin{itemize}
\tightlist
\item
  \textbf{Prefix.} The chain variables \(x_j\) turn on only through
  their predecessor and off only through their successor. \(h_4\) turns
  off only through \(x_1\), and \(z\) turns on only through \(x_k\).
  Starting from all off, the chain \((h_4,x_1,\dots,x_k,z)\) therefore
  always has the form \(1\cdots10\cdots0\).
\item
  \textbf{Isolation.} The interior variables \(x_1,\dots,x_k\) appear in
  no action other than the chain actions.
\item
  \textbf{One-way track.} Track variables are preconditions only of
  track actions. So the track never influences the controller or the
  chain.
\end{itemize}

We call the \(k+6\) variables \(h_0,\dots,h_4,x_1,\dots,x_k,z\) the
\emph{controller part}, and a state of these variables a
\emph{controller state}.

\section{Eliminating the track}\label{sec:track}

A track state is a word \(w = w_1\cdots w_L \in \{0,1\}^L\). Put
\(w_{L+1} = 0\) and
\[r_i = \#\{\, j : i \le j \le L,\ w_j \ne w_{j+1} \,\}, \qquad r = r_1.\]
Call a moment at which \(h_0 = 1\) a \emph{plus opportunity}, and one at
which \(h_3 = 0\) a \emph{minus opportunity}.

\begin{lemma}[track lower bound]\label{lem:tracklb}
On any plan from $\mathbf 0$ to a state with track word $w$, each $c_i$ flips at least $r_i$ times. Moreover, the
flips of $c_1$ happen at $r$ (or more) moments $t_1 \le \dots \le t_r$, where $t_j$ is a plus opportunity for odd $j$
and a minus opportunity for even $j$.
\end{lemma}

\begin{proof}
For $i < L$, $c_{i+1}$ changes only by copying: it turns on only while $c_i = 1$ and off only while $c_i = 0$. Its
flips alternate on, off, on, \dots, because it starts at $0$. Just before each flip of $c_{i+1}$, $c_i$ already holds
the new value. So $c_i$ must change before the first flip of $c_{i+1}$ and between any two consecutive ones, which
gives $f_i \ge f_{i+1}$, where $f$ counts flips.

At the last flip of $c_{i+1}$, $c_i$ equals $w_{i+1}$. If $w_i \ne w_{i+1}$, then $c_i$ changes again later, so
$f_i \ge f_{i+1} + [w_i \ne w_{i+1}]$. If $c_{i+1}$ never flips, then $w_{i+1} = 0$, and parity from the zero start
gives $f_i \ge [w_i \ne 0]$. The same parity argument gives $f_L \ge [w_L \ne 0] = r_L$. Induction downward from $L$
gives $f_i \ge r_i$.

$c_1$ changes only through the two writes. Its flips alternate, starting with on, so its $j$-th flip uses a plus
opportunity for odd $j$ and a minus opportunity for even $j$.
\end{proof}

\begin{lemma}[attainability]\label{lem:trackub}
Suppose the controller part passes through moments $t_1 \le \dots \le t_r$ as in Lemma \ref{lem:tracklb}. Then
inserting track steps at those moments, without changing any controller step, reaches track word $w$ with exactly
$r_i$ flips of each $c_i$.
\end{lemma}

\begin{proof}
If $r = 0$, then $w = 0^L$, and the empty sequence of track steps realizes it. Suppose $r \ge 1$, and let
$j_1 > j_2 > \dots > j_r$ be the indices $j$ with $w_j \ne w_{j+1}$. At moment $t_m$, write $v_m$ to $c_1$, where
$v_m = 1$ for odd $m$ and $0$ for even $m$, and copy it through $c_1, \dots, c_{j_m}$.
\begin{itemize}
\item \textbf{Every write changes a bit.} Before step $m$, the prefix $c_1 \cdots c_{j_m}$ holds $v_{m-1}$, since
  $j_m < j_{m-1}$, and $v_m \ne v_{m-1}$. Before step 1, everything is 0.
\item \textbf{The word ends at $w$.} Positions after $j_1$ stay $0$, which is $w$ there. The run of $w$ ending at $j_m$
  receives $v_m$, and these values alternate exactly as the runs of $w$ do.
\item \textbf{The flip counts are exact.} Bit $i$ flips once at each step with $j_m \ge i$, which is $r_i$ times.
\end{itemize}
Consecutive writes at one moment are allowed when both guards hold.
\end{proof}

For a cost function \(\kappa\) that assigns a nonnegative cost to each
step of the controller part, let \(V^\kappa_r(s)\) be the least cost of
a walk of the controller part from \(\mathbf 0\) to controller state
\(s\) that passes through moments \(t_1 \le \dots \le t_r\) as in Lemma
\ref{lem:tracklb}, or \(\infty\) if there is none. Two cost functions
matter:

\begin{itemize}
\tightlist
\item
  the \textbf{unit cost}, in which every step costs 1, written \(V_r\);
\item
  the \textbf{single-variable cost} \((v)\), in which a flip of the
  controller variable \(v\) costs 1 and every other step, including
  every track step, costs 0.
\end{itemize}

\begin{proposition}[decomposition]\label{prop:decomp}
Let $s$ be a controller state and $w$ a track word, with $r = r_1(w)$.
\begin{enumerate}
\item In $[0, \infty]$, $d(s, w) = V_r(s) + \sum_i r_i$.
\item If $(s, w)$ is reachable, then $\mu_v(s, w) = V^{(v)}_r(s)$ for every controller variable $v$, and
  $\mu_{c_i}(s, w) = r_i$ for every track variable.
\end{enumerate}
\end{proposition}

\begin{proof}
Controller steps and track steps are disjoint, and track steps do not affect the controller. For part 1, the lower
bound comes from Lemma \ref{lem:tracklb} and the definition of $V$; if $V_r(s) = \infty$, no plan reaches $(s, w)$.
The matching plan comes from Lemma \ref{lem:trackub}, applied to an optimal controller walk.

For part 2, project any plan to $(s, w)$ onto the controller part. The result supplies $r$ opportunities, so it flips
$v$ at least $V^{(v)}_r(s)$ times. Conversely, a walk attaining $V^{(v)}_r(s)$, completed with track steps by
Lemma \ref{lem:trackub}, reaches $(s, w)$. The track variables attain $r_i$ by the two lemmas.
\end{proof}

For every \(w\), \(r \le L\) and \(\sum_i r_i \le L(L+1)/2\). Both are
equalities for the alternating word ending in 1 (\(w_i = 1\) exactly
when \(L - i\) is even). The alternating word ending in 0 needs only
\(L - 1\) demands.

\section{The controller with one interior
variable}\label{sec:controller}

Throughout this section \(k=1\). Write \(x=x_1\) for the sole interior
variable. We need the costs at every controller endpoint because
projecting a longer chain can leave \(x\) either on or off.

\textbf{Recurrence.} For an assignment \(\alpha\) of values in
\([0,\infty]\) to controller states, let \(\mathrm{cl}^\kappa(\alpha)\)
be its shortest-path closure under cost \(\kappa\): the value at \(s\)
is the least \(\alpha(t)\) plus walk cost from \(t\) to \(s\). Let
\(g_r\) be the guard of the \(r\)-th opportunity: \(h_0 = 1\) for odd
\(r\), and \(h_3 = 0\) for even \(r\).

\begin{lemma}\label{lem:recurrence}
$V^\kappa_0$ is the closure of the assignment that gives $\mathbf 0$ the value $0$ and every other state the value
$\infty$. For $r \ge 0$, $V^\kappa_{r+1}$ is the closure of $V^\kappa_r$ restricted to the states satisfying $g_{r+1}$
(the value $\infty$ elsewhere).
\end{lemma}

\begin{proof}
Split a walk that supplies $r+1$ opportunities at the moment $t_{r+1}$. The part before is a walk supplying $r$
opportunities that ends at a state satisfying $g_{r+1}$. The part after is an arbitrary walk. Zero steps between
opportunities are allowed, and steps after the last opportunity are included in the closure.
\end{proof}

Requiring more opportunities never lowers a minimum, so
\(V^\kappa_{r+1} \ge V^\kappa_r\) pointwise.

\textbf{Why two classes.} Once at least one demand has been imposed,
adding two further demands follows a simple pattern. At some controller
endpoints the extra demands cost nothing; at the others they cost a
fixed amount more. (This fails for the step from zero to two demands:
some endpoints then cost 2 more.) The certificate finds the two classes,
\(C\) (no extra cost) and \(H\) (fixed extra cost), and checks two
separate properties:

\begin{itemize}
\tightlist
\item
  \textbf{forward closure:} once a walk enters \(C\), it cannot return
  to \(H\), so every walk ending in \(H\) starts from a seed in \(H\);
\item
  \textbf{restricted seeding:} walks from \(H\) into \(C\) do exist, but
  seeds in \(C\) alone already attain the minimum costs on \(C\) in the
  two reference transitions.
\end{itemize}

Together these make the values on \(H\) shift by a constant every two
demands while the values on \(C\) stay fixed. That is what lets a finite
computation decide the behaviour for all \(r\).

\textbf{The certificate.} Let the collection \(\mathcal K\) consist of
the unit cost and the single-variable costs \((v)\) for each of the
seven controller variables. We compute \(V^\kappa_0,\dots,V^\kappa_3\)
for each \(\kappa\in\mathcal K\) on the 128 assignments of this
controller. Let \(R\) be the set of reachable controller states. Let
\(H\) be the set of states in \(R\) where the unit vector satisfies
\(V_3 > V_1\), and let \(C = R \mathbin{\backslash} H\). Maxima of
controller costs are taken over \(R\). Let \(s^*_r\) be the controller
state with all chain variables on and \(h_0,\dots,h_4\) given by the
mask \(22\) (\(h_1, h_2, h_4\) on; \(h_0\) is the low bit) for odd
\(r\), and by \(31\) for even \(r\).

\begin{proposition}[finite facts]\label{prop:cert}
The one-copy controller has the following properties.
\begin{enumerate}
\item[(F1)] For every $\kappa \in \mathcal K$, the vectors $V^\kappa_0,\dots,V^\kappa_3$ are finite precisely on $R$, with
  $|R|=45$, $|C|=9$ and $|H|=36$.
\item[(F2)] $C$ is closed under steps: no step leads from $C$ into $H$.
\item[(F3)] For every $\kappa \in \mathcal K$, $V^\kappa_3 = V^\kappa_1$ on $C$, and $V^\kappa_3 = V^\kappa_1 +
  \Delta_\kappa$ on $H$ for a constant $\Delta_\kappa \ge 0$. In the order $h_0,h_1,h_2,h_3,h_4,x,z$,
  the increments are $2,4,4,2,8,8,8$. Their sum is the unit increment $\Delta=36$.
\item[(F4)] For every $\kappa \in \mathcal K$, restricting the seeds to $C$ in the transitions $1 \to 2$ and $2 \to 3$
  gives the same values on $C$.
\item[(F5)] At $r = 0, 1, 2, 3$, the unit vector equals the sum of the single-variable vectors, pointwise.
\item[(F6)] The largest unit values for $r=0,1,2,3$ are $29,47,65,83$, each attained uniquely.
  For $r=1,2$ the maximizer is $s^*_r\in H$. At all four phases $V^{(x)}_r\le 4r+7$ on $R$.
  At $s^*_r$ for $r=1,2$ the minima in the order above are
  $r+1,2r+3,2r+3,r+1,4r+7,4r+7,4r+7$.
\item[(F7)] Exactly ten states in $R$ have $h_4=1$, $x=0$ and $z=0$.
\end{enumerate}
\end{proposition}

These are finite computations, checked by \texttt{certificate.py}
(Appendix A gives a check-by-check map).

\begin{lemma}[induction]\label{lem:induction}
Let $\kappa \in \mathcal K$ and $r \ge 1$, and write $r = p + 2t$ with $p \in \{1,2\}$. Then
$V^\kappa_r = V^\kappa_p$ on $C$, and $V^\kappa_r = V^\kappa_p + t\,\Delta_\kappa$ on $H$.
\end{lemma}

\begin{proof}
The cases $r = 1, 2$ are trivial. Assume the statement for $r$, and compare the transition $r \to r+1$ with the
reference transition $p \to p+1$. Both use the same guard, since $r \equiv p \pmod 2$.
\begin{itemize}
\item \textbf{Targets in $H$.} By (F2), states of $H$ are reached only from seeds in $H$, in both transitions. Those
  seeds are shifted by the common constant $t\Delta_\kappa$. So the values on $H$ are the reference values plus
  $t\Delta_\kappa$.
\item \textbf{Targets in $C$.} The seeds in $C$ equal the reference seeds, and by (F4) they alone produce the
  reference values on $C$. The seeds in $H$ are shifted upward, since $\Delta_\kappa \ge 0$, so they cannot do better.
  So the values on $C$ are the reference values.
\item \textbf{The wrap.} If $p = 1$, the reference result is $V^\kappa_2$, which is the claim for $r + 1 = 2 + 2t$. If
  $p = 2$, the reference result is $V^\kappa_3$, which by (F3) equals $V^\kappa_1$ on $C$ and $V^\kappa_1 +
  \Delta_\kappa$ on $H$. That is the claim for $r + 1 = 1 + 2(t+1)$.
\end{itemize}
The support stays $R$, so every reachable controller state can supply arbitrarily many opportunities.
\end{proof}

\begin{corollary}\label{cor:smallk}
For every $r\ge0$ in the one-copy controller,
\begin{enumerate}
\item $\max_{s \in R} V_r(s) = 29+18r$, attained only at $s^*_r$ when $r \ge 1$;
\item $V_r = \sum_v V^{(v)}_r$ pointwise on $R$, the sum running over the controller variables;
\item $V^{(x)}_r \le 4r + 7$ on $R$, with equality at $s^*_r$ when $r \ge 1$;
\item for $r \ge 1$, the single-variable values at $s^*_r$ are $r+1,\ 2r+3,\ 2r+3,\ r+1$ for $h_0, \dots, h_3$, and
  $4r + 7$ for $h_4$, $x$ and $z$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $r = 0$, parts 1 and 2 are (F6) and (F5), and part 3 is the $r = 0$ bound of (F6). For $r \ge 1$, write
$r = p + 2t$ as in Lemma \ref{lem:induction}.
\begin{itemize}
\item \textbf{Part 2.} It holds at $p$ by (F5), and the increments of (F3) sum to the unit increment.
\item \textbf{Part 3.} By the lemma, $V^{(x)}_r = V^{(x)}_p + 8t$ on $H$ and $V^{(x)}_p$ on $C$. Since
  $V^{(x)}_p \le 4p + 7$ (F6), both are at most $4r + 7$. Equality holds at $s^*_p \in H$ (F6), and $s^*_r = s^*_p$
  because $r \equiv p \pmod 2$.
\item \textbf{Part 4.} At $s^*_p \in H$ the values are those of (F6), and each grows by its increment of (F3) per two
  demands: $2, 4, 4, 2$ and $8$. This gives the stated linear forms.
\item \textbf{Part 1.} The values on $C$ stay fixed, while every value on $H$ grows by $t\Delta$. The largest value at
  phase $p$ is attained only at $s^*_p \in H$ (F6). Shifting all of $H$ by the same amount keeps $s^*_p$ strictly above the
  rest of $H$, and the fixed values on $C$ stay below it. So the largest value at phase $r$ is attained only at
  $s^*_r = s^*_p$, and equals $\max V_p + t\Delta$, which is the stated formula.
\end{itemize}
\end{proof}

By Corollary \ref{cor:smallk}(2), a shortest controller walk to \(s\)
with \(r\) opportunities makes exactly \(V^{(v)}_r(s)\) flips of each
controller variable \(v\). Its length is the sum of its flips, and each
term is at least its minimum. We call such a walk \emph{simultaneously
minimal}.

\section{Stretching to every chain length}\label{sec:stretch}

One interior variable suffices to analyze a chain of any length. To
bound the flips of a particular copy, we keep that copy and delete the
others. To attain all the bounds together, we first make the copies
agree. If the target is mixed, one final sweep over part of the chain
finishes the plan.

Write \(x\) for the sole interior variable of \(G(L,1)\). Call all
variables other than the interior copies \emph{exterior}, including
\(h_4\), \(z\) and the track. For a full state \(u\) of \(G(L,k)\) let
\(u_b\) be the state of \(G(L,1)\) with the same exterior and \(x=b\).
Use \(d_1\) and \(\mu^1\) for distances and minima in \(G(L,1)\). By
Proposition \ref{prop:decomp} and Corollary \ref{cor:smallk}(2), every
reachable \(u_b\) admits a plan attaining all its minima simultaneously.

\begin{lemma}[projection and expansion]\label{lem:proj}
Fix $1 \le j \le k$. Every plan of $G(L,k)$ projects to a plan of $G(L,1)$ by retaining $x_j$ as $x$,
preserving all flips of the retained variables. Conversely, a plan of $G(L,1)$ expands to a plan
of $G(L,k)$ in which each copy flips as often as $x$ and all exterior flip counts are preserved.
\end{lemma}

\begin{proof}
In projection, omit the steps of the deleted copies. When $x_j$ turns on, its predecessor is on,
so the prefix property gives $h_4=1$. When $x_j$ turns off, its successor is off, so $z=0$.
Thus the corresponding flip of $x$ is legal. Turning $h_4$ off requires $x_1=0$, which implies
$x_j=0$. Turning $z$ on requires $x_k=1$, which implies $x_j=1$. No other exterior action
reads an interior variable.

For expansion, replace each change of $x$ by a sweep of all $k$ copies. Turn them on from
left to right, starting with $h_4=1$, or off from right to left, starting with $z=0$. Each step
after the first reads the copy just changed. Between sweeps the copies agree, so the boundary
tests for $h_4$ and $z$ still hold whenever required.
\end{proof}

\begin{lemma}[two choices of endpoint]\label{lem:toggle}
Suppose $h_4=1$ and $z=0$ in the prescribed exterior, and at least one of $u_0,u_1$ is reachable.
Then both are reachable, and
\[
  \mu^1_v(u_0)=\mu^1_v(u_1)\quad(v\text{ exterior}),\qquad
  \big|\mu^1_x(u_0)-\mu^1_x(u_1)\big|=1.
\]
\end{lemma}

\begin{proof}
The actions $+h_4\to+x$ and $-z\to-x$ allow a final step in either direction between
the two endpoints. Appending this step to a plan minimizing the flips of $v$ leaves that
count unchanged for every exterior $v$. Applying the argument in both directions gives equality.
For $x$ the same argument bounds the difference by one. Since $x$ starts off, the minimum is
even at $u_0$ and odd at $u_1$, so the difference is exactly one.
\end{proof}

\begin{proposition}[one representative]\label{prop:stretch}
Let $u$ be reachable in $G(L,k)$ and put $b_j=u(x_j)$. Among the values occurring in the interior,
choose $b$ minimizing $a_b=\mu^1_x(u_b)$. Write $m$ for the number of copies with $b_j\ne b$.
Then
\begin{align*}
  \mu_v(u)&=\mu^1_v(u_b) &&(v\text{ exterior}),\\
  \mu_{x_j}(u)&=\mu^1_x(u_{b_j}) &&(1\le j\le k),\\
  d(u)&=d_1(u_b)+(k-1)a_b+m=\sum_v\mu_v(u).
\end{align*}
\end{proposition}

\begin{proof}
Project onto each $x_j$ in turn. This proves reachability of every endpoint used in the
statement and gives the stated lower bounds for the individual counts. For a mixed interior,
the prefix property forces $h_4=1$ and $z=0$, so Lemma \ref{lem:toggle} applies.

Expand a simultaneously minimal plan to $u_b$. The exterior counts are already minimal,
and each copy has flipped $a_b$ times. If $m=0$ the plan is complete. Otherwise the target
interior is $1^p0^{k-p}$ with $0<p<k$. If $b=0$, turn on the first $p$ copies from left to
right. If $b=1$, turn off the last $k-p$ copies from right to left. The same boundary
conditions enable these partial sweeps. Exactly the $m$ disagreeing copies flip once more.
By Lemma \ref{lem:toggle} each needs precisely that extra flip. Thus one plan attains all the
lower bounds. Expansion and the final sweep add $(k-1)a_b+m$ steps.
\end{proof}

\textbf{A mixed endpoint.} Take \(k=3\), leave the track off and require
exactly \(h_1,h_4,x_1,x_2\) to be on. The interior pattern is \(110\).
In the one-copy system the sequence of effects \(+h_4,+x,+z,+h_1,-z\)
reaches \(u_1\) in five steps. Each is necessary because setting \(h_1\)
requires \(z\), which must then be cleared. Thus \(d_1(u_1)=5\) and
\(a_1=1\). Ending with \(x\) off requires one further flip, so
\(a_0=2\). Expanding from \(u_1\) gives \(111\) and clearing \(x_3\)
finishes the plan in \(5+2\cdot1+1=8\) steps.

\section{Proof of the main theorem}\label{proof-of-the-main-theorem}

\textbf{Distance and uniqueness.} For a reachable one-copy endpoint with
track word \(w\), put \(r=r_1(w)\). By Proposition \ref{prop:decomp} and
Corollary \ref{cor:smallk},
\[d_1(u_b)\le 29+18r+\sum_i r_i(w)\le D(L,1),\qquad
\mu^1_x(u_b)\le 4r+7\le 4L+7.\] Equality in the distance bound requires
the alternating track ending in 1, since each \(r_i(w)\le L-i+1\) and
equality throughout requires every adjacent pair of the padded word to
differ. Then \(r=L\ge1\), and the unique maximizing controller is
\(s^*_L\). Reachability follows from Lemma~\ref{lem:induction} and
Proposition~\ref{prop:decomp}.

Now keep any one copy, say \(x_1\). Proposition \ref{prop:stretch} and
Lemma \ref{lem:toggle} give the same exterior minima for either
occurring value, so \[d(u)=d_1(u_{b_1})+\sum_{j=2}^k \mu^1_x(u_{b_j})
\le D(L,1)+(k-1)(4L+7)=D(L,k).\] Equality forces the projection onto
\(x_1\) to be the one-copy maximizer. In particular \(z=1\), so the
prefix property forces every copy on. Conversely, expanding the one-copy
maximizer reaches this state, and each copy has minimum \(4L+7\) by
Corollary \ref{cor:smallk}(3). This proves uniqueness and the distance
formula. The sum identity for every reachable state is part of
Proposition \ref{prop:stretch}.

\textbf{Reachable states.} Every one-copy controller state in \(R\)
supports every track word by Lemma \ref{lem:induction} and Proposition
\ref{prop:decomp}. Fix a word. Projection and expansion give exactly
\(45\) states with uniform interior, one for each controller state in
\(R\). For a mixed interior, projecting onto the last copy gives
\(x=0\), \(h_4=1\) and \(z=0\). There are exactly ten such controller
states by (F7). Each lifts to every split \(1^p0^{k-p}\) with
\(1\le p<k\), by expanding from \(x=0\) and turning on the first \(p\)
copies. The last-copy projection and the split recover the choices
uniquely. Thus there are \(45+10(k-1)=35+10k\) states per word, giving
\((35+10k)2^L\) in all.

\Needspace{10\baselineskip}
\begin{corollary}[profile of the farthest state]\label{cor:profile}
Let $g$ be the unique farthest state. For all $L, k \ge 1$,
$$\mu_{h_0}(g) = \mu_{h_3}(g) = L + 1,\qquad \mu_{h_1}(g) = \mu_{h_2}(g) = 2L + 3,$$
$$\mu_{h_4}(g) = \mu_{x_j}(g) = \mu_z(g) = 4L + 7,\qquad \mu_{c_i}(g) = L - i + 1.$$
\end{corollary}

\begin{proof}
At the maximizing state the interior is uniformly on. Proposition \ref{prop:stretch}
therefore transfers the one-copy counts from Proposition \ref{prop:decomp}(2) and
Corollary \ref{cor:smallk}(4) with $r=L$ to all $k$ copies. The track values are $r_i = L - i + 1$ for the alternating word ending in 1.
\end{proof}

Summing the profile shows where the length comes from:
\[D(L,k) \;=\; \underbrace{\tfrac{L(L+1)}{2}}_{\text{track}} \;+\; \underbrace{6L + 8}_{h_0,\dots,h_3}
\;+\; \underbrace{(k+2)(4L+7)}_{\text{chain } h_4, x_1, \dots, x_k, z}.\]
The track gives the \(L^2/2\) of the earlier construction. The chain
adds \(4L + 7\) for each of its \(k + 2\) variables, and that product
\(4Lk\) is what raises the leading coefficient.

\begin{remark}\label{rem:samevector}
By part 3 of Theorem \ref{thm:main}, every shortest plan $P$ to a reachable state $s$ makes exactly $\mu_v(s)$ flips of
each variable $v$: each count is at least $\mu_v(s)$, and their sum is $d(s) = \sum_v \mu_v(s)$. So all shortest plans
to $s$ have the same per-variable flip counts. For the farthest state, these are the counts of
Corollary \ref{cor:profile}.
\end{remark}

\textbf{Checks.} Independently of the proof, plain breadth-first search
over all \(2^n\) states confirms, for \(L \le 6\) and \(k \le 4\)
(\(n \le 16\)):

\begin{itemize}
\tightlist
\item
  the distance identity of Proposition \ref{prop:decomp} at every
  reachable state;
\item
  the value of \(D(L,k)\), and that the farthest state is unique;
\item
  the number of reachable states;
\item
  for \(n \le 13\), the identity \(d = S\) at every reachable state, and
  the profile of Corollary \ref{cor:profile}.
\end{itemize}

\Needspace{14\baselineskip}

\section{\texorpdfstring{A worked example: \(L = 5\), \(k = 2\),
\(n = 13\)}{A worked example: L = 5, k = 2, n = 13}}\label{sec:example}

The thirteen switches of the introduction form \(G(5,2)\). The farthest
state has the alternating track \(c_1\cdots c_5 = 10101\), controller
mask \(22\) (since \(L = 5\) is odd), and \(x_1 = x_2 = z = 1\).

\begin{itemize}
\tightlist
\item
  \textbf{Track.} The padded word \(101010\) has changes at positions
  \(5, 4, 3, 2, 1\), so \(r = 5\), and the track bits flip
  \(r_1, \dots, r_5 = 5, 4, 3, 2, 1\) times: 15 track steps (Lemmas
  \ref{lem:tracklb} and \ref{lem:trackub}).
\item
  \textbf{Controller.} The one-copy controller costs \(29+18\cdot5=119\)
  steps by Corollary \ref{cor:smallk}. The second copy adds
  \(4\cdot5+7=27\) steps by Proposition \ref{prop:stretch}, giving
  \(146\) controller steps. By Corollary \ref{cor:profile}, \(h_4\),
  \(x_1\), \(x_2\) and \(z\) each flip \(4 \cdot 5 + 7 = 27\) times,
  \(h_1\) and \(h_2\) 13 times, and \(h_0\) and \(h_3\) 6 times:
  \(4 \cdot 27 + 2 \cdot 13 + 2 \cdot 6 = 146\).
\item
  \textbf{Total.} \(D(5, 2) = 146 + 15 = 161\). This exceeds
  \(13^2/2 + 5.5\cdot 13 = 156\), the threshold of {[}4{]}, and the
  earlier construction's \((13^2 + 11\cdot 13 - 50)/2 = 131\).
\end{itemize}

The goal has nine bits on. In a shortest plan, the remaining
\(161-9=152\) flips form 76 pairs of opposite changes on individual
variables. The profile shows exactly where this extra work occurs.

With \(k = 3\) copies instead (\(n = 14\), keeping \(L = 5\)), the extra
copy adds another 27 steps: \(D(5,3) = 188\).

\section{Optimizing the split}\label{sec:optimize}

Put \(k = n - 6 - L\). Then
\[D = -\tfrac72 L^2 + \left(4n - \tfrac{33}{2}\right)L + 7n - 20, \qquad 1 \le L \le n - 7.\]
The real maximizer is \(L^* = (8n - 33)/14\), with maximum value
\((64n^2 - 136n - 31)/56\). For \(n \ge 11\), \(L^*\) lies in
\([1, n-7]\). The best integer is within \(1/2\) of \(L^*\), so rounding
loses at most \(\tfrac72 \cdot \tfrac14 = \tfrac78\). The loss equals
\(7/8\) when \(L^*\) lies halfway between integers, as at \(n = 12\).

\begin{proof}[Proof of Corollary \ref{cor:floor}]
Let $D^*$ be the best integer value, and $M = (64n^2-136n-31)/56$. Then $D^* \le M$, and for $n \ge 11$,
$D^* \ge M - 7/8$. An integer in $[M - 7/8, M]$ equals $\lfloor M\rfloor$, unless the fractional part of $M$ exceeds
$7/8$. In that case the interval contains no integer, which contradicts the existence of $D^*$. So
$D^* = \lfloor M \rfloor$. For $n = 10$, $\lfloor M \rfloor = 89 = D(3, 1)$ directly.
\end{proof}

Enumerating every feasible \(L\) confirms \(D^* = \lfloor M\rfloor\) for
all \(10 \le n \le 1000\). The formula overstates at \(n = 8, 9\) (53
and 70, against optima 48 and 68).

\begin{proof}[Proof of Corollary \ref{cor:refute}]
For $n \ge 11$, $D^* \ge M - 7/8$, and $M - 7/8 - (n^2/2 + Cn)$ is a quadratic in $n$ with positive leading
coefficient $8/7 - 1/2 = 9/14$. At $n = 13$, $D(5, 2) = 161$ (Section \ref{sec:example}).
\end{proof}

\Needspace{19\baselineskip}

Table \ref{tab:compare} compares the bound with the earlier construction
at its farthest state (Appendix B) and with the threshold of {[}4{]}.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $(n^2+11n-50)/2$ & $\lfloor(64n^2-136n-31)/56\rfloor$ & best $(L,k)$ & $n^2/2 + 5.5n$ \\
\midrule
10 & 80 & 89 & (3, 1) & 105 \\
12 & 113 & 134 & (4, 2), (5, 1) & 138 \\
13 & 131 & 161 & (5, 2) & 156 \\
14 & 150 & 189 & (6, 2) & 175 \\
16 & 191 & 253 & (7, 3) & 216 \\
20 & 285 & 408 & (9, 5) & 310 \\
30 & 590 & 955 & (15, 9) & 615 \\
50 & 1500 & 2735 & (26, 18) & 1525 \\
100 & 5525 & 11185 & (55, 39) & 5550 \\
\bottomrule
\end{tabular}
\caption{The construction against the earlier engine (Appendix B) and against the threshold $n^2/2 + 5.5n$ of [4].}\label{tab:compare}
\end{table}

\begin{remark}
A fixed track length is not enough. For each fixed $L$, the distance is linear in $n$. The best of
$L = 1, \dots, 7$ ends as $35n - 307$, which ties the engine at $n = 47$ and falls behind from $n = 48$. The quadratic
bound needs $L$ to grow with $n$, which is why the uniform analysis is needed.
\end{remark}

\Needspace{12\baselineskip}

\section{Discussion}\label{discussion}

\textbf{Small values.} For \(n = 8\) and \(9\) the construction gives
only 48 and 68. Other explicit systems do better. The 50-step system of
{[}3{]}, with one chain variable inserted at its variable 4 (one-based),
reaches 60 at \(n = 8\). A 49-step seven-variable system found in our
searches, stretched by two chain variables, reaches 71 at \(n = 9\). The
accompanying repository includes both, and breadth-first search verifies
them.

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
\(n\) & largest in {[}3, Table 1{]} & best recorded in {[}4{]} & explicit example here \\
\midrule
8 & 57 & 59 & 60 \\
9 & 65 & 65 & 71 \\
\bottomrule
\end{tabular}
\end{center}

These are explicit examples, not extremal values.

\textbf{Beyond \(8/7\).} The coefficient comes from the marginal rate of
four forced flips of \(h_4\) per demand. For a stretchable controller
with marginal forced-flip rate \(a > 1\), under the same track and
expansion arguments, the optimal split \(L \approx \tfrac{a}{2a-1}\,n\)
would give leading coefficient \(a^2/(4a-2)\). Exploratory searches did
not find a higher rate. They covered single and double edits of the
twelve controller actions, the choice of write guards, random
controllers with five and six variables, and one way of coupling two
controllers, and they measured rates over a finite window of demands.
These finite searches establish neither a universal rate bound nor the
optimality of the present construction. Two questions are open:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Does some fixed finite controller have an asymptotic forced-flip rate
  above four?
\item
  Are the achievable rates unbounded as the number of controller
  variables grows?
\end{enumerate}

For a fixed controller that supports arbitrarily many demands, a
repeatable walk gives a finite cost per demand, so its rate is finite;
the second question is the more consequential one. An unbounded rate, if
the stretching argument carried over, would rule out every quadratic
upper bound.

\textbf{What remains open.} The polynomial-length question for
STRIPS\(^1_1\) is untouched: a quadratic lower bound is consistent with
polynomial plans. The exact values of \(\mathcal L(n)\) for \(n \ge 7\)
are open, and so is the asymptotic growth rate of \(\mathcal L(n)\) and,
if it is quadratic, the optimal leading coefficient.

\section{Conclusion}\label{conclusion}

The thirteen-switch example illustrates the source of the lower bound. A
switch may have to change repeatedly because other actions depend on its
value. Stretching that switch into an ordered chain forces every
interior copy to repeat those changes. Optimizing the division of
variables between track and chain gives
\(\mathcal L(n) \ge \lfloor (64n^2-136n-31)/56 \rfloor\) for
\(n \ge 10\). The leading coefficient \(8/7\) more than doubles the
strongest earlier coefficient we identified and rules out the
conjectured bound \(n^2/2+Cn\) for every fixed \(C\).

For every \(L,k \ge 1\), we identify the unique farthest reachable
state, determine its distance and count all reachable states. We also
show that all shortest plans to any one reachable state have the same
per-variable flip counts. These formulas give exact benchmarks for
checking both the length of a plan and how often it changes each
variable. Whether every solvable instance of STRIPS\(^1_1\) admits a
polynomial-length plan remains open.

\Needspace{11\baselineskip}

\section{Formal verification and reproducibility}\label{sec:lean}

\textbf{Lean verification.} The theorem
\texttt{StripsPilot.Full.All.main} in \texttt{All.lean} proves all three
parts of Theorem \ref{thm:main} for every positive \(k,L\). It uses a
finite list of actions on \(L+k+6\) Boolean addresses. The formal
semantics permit an enabled action to write a value already held. Such a
step consumes one action and makes no flip. Deleting it preserves
executability and the endpoint, so allowing these steps leaves all
minima unchanged.

The formal proof checks the controller costs by a second method.
Candidate flip counts for phases 0, 1 and 2 and their two-demand
increments define a label for each variable. Lean checks that an action
increases a label by at most its charge to that variable, and that a
permitted observation cannot increase any label. Starting with zero
labels, these inequalities give lower bounds along every walk. In the
reverse direction, every listed state and phase other than the initial
pair has a predecessor attaining equality in all coordinates. Either a
controller step decreases the sum of the labels by one when traced
backwards, or an observation decreases the phase by one. Induction on
their sum yields a walk attaining every bound. Comparing both initial
values and increments extends the finite checks to all phases. The
formalization also checks the endpoint identities in Lemma
\ref{lem:toggle} directly from the labels.

The theorem \texttt{goalProfile} proves Corollary \ref{cor:profile} in
the model counting actual changes. In \texttt{Full.lean},
\texttt{main\_bound} proves Corollary \ref{cor:floor} by exhibiting a
finite task at the stated length. For every natural \(C\),
\texttt{counterexamples} proves the strict inequality of Corollary
\ref{cor:refute} for every \(n\ge 2C+10\). For a real constant, take a
nonnegative integer at least as large. This last observation and the
separate derivation in Appendix B are outside the formalization.

\textbf{Reproduction.} Run \texttt{./verify.sh} in the accompanying
\texttt{lean/} directory with Lean 4.33.1. The build uses the standard
library and requires no Python execution. The kernel checks the supplied
data. The axiom audit for the main results reports only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In the repository root, run \texttt{python3 -I verify\_all.py} to
reproduce the finite computations, optimization checks and examples with
the Python standard library. The checks include deliberate corruptions
and independent breadth-first searches.

\textbf{Version information.} The earlier Python programs and examples
are archived in version 1.1.0
(\url{https://doi.org/10.5281/zenodo.25602666}). The Lean proof and
revised one-copy certificate postdate that archive. The project
repository is \url{https://github.com/Mind37/strips11-quadratic}.

\section*{Acknowledgments}\label{acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}

The controller and track of Section \ref{sec:construction} are from the
lean4-strips11 project {[}4{]}, which also established a forced-write
bound for its fixed goal. The software, computations and drafting of
this paper were carried out with assistance from Anthropic Claude Opus
5.5. A second AI system, OpenAI Astra 6.3, drafted the first version of
the uniform argument. The argument was then reviewed claim by claim, and
the accompanying programs independently checked the finite computations
it uses. OpenAI Codex assisted with the Lean formalization and the
one-representative proof in this revision. The author takes
responsibility for the paper.

\Needspace{20\baselineskip}

\section*{References}\label{references}
\addcontentsline{toc}{section}{References}

{[}1{]} T. Bylander, The computational complexity of propositional
STRIPS planning, \emph{Artificial Intelligence} 69 (1994), 165--204.
\url{https://doi.org/10.1016/0004-3702(94)90081-7}

{[}2{]} S. Edelkamp and A. Jonsson, On the complexity of STRIPS\(^1_1\),
in \emph{Proc. Workshop on Planning, Scheduling, Configuration and
Design (PuK 2024)}, held with KI 2024.
\url{https://www.puk-workshop.de/rc_images/complexitystrips1_32_.pdf}

{[}3{]} S. Edelkamp, J. Fink, P. Gregor, A. Jonsson and B. Nebel,
Intermediate results on the complexity of STRIPS\(^1_1\),
arXiv:2602.08708v1 (2026). \url{https://arxiv.org/abs/2602.08708v1}

{[}4{]} galvusdamor/lean4-strips11, public research repository, commit
\texttt{c913201} (8 December 2026). The controller and track:
\texttt{engine.py}. The forced-write theorem:
\texttt{lean/Strips11/M8Gate.lean}, lines 928--987,
\url{https://github.com/galvusdamor/lean4-strips11/blob/c913201dea5c86d1de9e17fb5fd248c82ae1311d/lean/Strips11/M8Gate.lean\#L928-L987}.
The conjecture: \texttt{HANDOFF.md}, \S{}48 addendum 126, lines
11216--11234,
\url{https://github.com/galvusdamor/lean4-strips11/blob/c913201dea5c86d1de9e17fb5fd248c82ae1311d/HANDOFF.md\#L11216-L11234}.

{[}5{]} M. Katz and C. Domshlak, Optimal additive composition of
abstraction-based admissible heuristics, in \emph{Proc. 18th
International Conference on Automated Planning and Scheduling (ICAPS
2008)}, AAAI Press, 2008, 174--181.

\appendix

\section{The finite certificate}\label{the-finite-certificate}

\texttt{certificate.py} builds the controller graph of Table
\ref{tab:actions}, without the track, for \(k = 1\) and \(k = 2\). Only
the one-copy computation enters the proof. The second serves as a
cross-check. It represents states as tuples of bits and uses
Bellman--Ford relaxation on the explicit edge list for unit and
individual costs.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lp{8cm}l@{}}
\toprule
Check & Assertion for the one-copy controller & Result \\
\midrule
F1 & Common support and sizes $|R|,|C|,|H|$ & $45,9,36$ \\
F2 & $C$ closed under steps & yes \\
F3 & Two-demand increments on $H$ & $2,4,4,2,8,8,8$ \\
F4 & Seeding from $C$ suffices on $C$ at $1\to2$ and $2\to3$ & yes \\
F5 & Unit cost equals the sum of individual minima & yes \\
F6 & Unique maxima for $r=0,1,2,3$ & $29,47,65,83$ \\
F6 & Maximizers, interior bounds and flip profiles as stated & yes \\
F7 & States in $R$ with $(h_4,x,z)=(1,0,0)$ & $10$ \\
\bottomrule
\end{tabular}
\caption{One-copy checks in \texttt{certificate.py} for Proposition \ref{prop:cert}.}\label{tab:cert}
\end{table}

For (F7), the masks of \(h_0,\dots,h_4\) in increasing order are
\(16,17,18,22,24,25,26,27,30,31\). Each allows both choices of \(x\)
when \(z=0\).

As diagnostics, which the proof does not use, the program also computes
the induction formula directly for every cost function at
\(r = 4, \dots, 20\), and the interior bound \(4r + 7\) up to
\(r = 20\).

\Needspace{8\baselineskip}

The full systems \(G(L,k)\) with \(L \le 6\) and \(k \le 4\) are checked
by breadth-first search, as in the Checks paragraph of the proof; for
\(n \le 13\) this includes the flip profile of Corollary
\ref{cor:profile}. With \texttt{-\/-corrupt}, the program also runs
three deliberately broken variants (the plus guard reversed, the action
\(-x_1\to-h_4\) deleted, and a wrong expected increment). Each must fail
its checks without raising an exception; an exception is reported as an
error, not a detection. The per-state vectors are written to
\texttt{outputs/uniform\_vectors.json}.

The command \texttt{python3\ -I\ verify\_all.py} runs the Python checks
and prints \texttt{ALL\ PASS} on success.

\Needspace{23\baselineskip}

\section{The original engine}\label{sec:engine}

The method of Sections \ref{sec:track} and \ref{sec:controller} applies
unchanged to the original controller of {[}4{]}: the five variables
\(h_0, \dots, h_4\), with the actions of Table \ref{tab:actions} in
which the four end-of-chain actions are replaced by \(+h_4\to-h_2\),
\(+h_4\to+h_1\), \(+h_3\to-h_4\) and \(-h_0\to-h_4\). It has the same
writes and track, and no chain, so \(n = L + 5\).

\begin{proposition}\label{prop:engine}
For the original engine with track length $L \ge 1$, the farthest state from the all-off start lies at distance
$$\frac{L(L+1)}{2} + 10L + 15 \;=\; \frac{n^2 + 11n - 50}{2}.$$
\end{proposition}

\begin{proof}
Proposition \ref{prop:decomp} holds as before, so $d(s, w) = V_r(s) + \sum_i r_i$. For the unit cost,
\texttt{certificate.py} checks the analogues of (F1)--(F4) and (F6) on the 32-state controller graph: there are 25 reachable controller states,
with $|C| = 7$ and $|H| = 18$; $C$ is closed under steps; $V_3 = V_1$ on $C$ and $V_1 + 20$ on $H$; restricted seeding
reproduces $C$; and the largest values on $R$ at $r = 0, \dots, 3$ are $15, 25, 35, 45$, attained for $r = 1, 2$ at
states of $H$ (masks 22 and 31), each by exactly one state.
The argument of Lemma \ref{lem:induction}, which uses only (F2)--(F4), then gives $\max_{s \in R} V_r(s) = 15 + 10r$ for
every $r \ge 0$, with the maximum attained in $H$ as in Corollary \ref{cor:smallk}. The alternating word ending in 1
maximizes $r$ and $\sum_i r_i$ at once, which gives the formula, and, as in Section 7, a unique farthest state;
substituting $L = n - 5$ gives the second form.
\end{proof}

The formula is the one observed in {[}4{]}; the derivation here is
independent of the proofs there. \texttt{certificate.py} also confirms
it by breadth-first search for \(L \le 9\) (\(n \le 14\)).

\end{document}